\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}
\usepackage[margin=28mm,top=25mm,bottom=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,tikz}
\usetikzlibrary{arrows.meta}
\pdfglyphtounicode{uniondisplay.1}{22C3}
\pdfglyphtounicode{uniondisplay}{22C3}
\definecolor{ink}{HTML}{162F40}
\definecolor{accent}{HTML}{04645F}
\definecolor{muted}{HTML}{4C6170}
\definecolor{light}{HTML}{EFF6F5}
\definecolor{warn}{HTML}{883D2D}
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Filling every seat under path independence},pdfauthor={Shijun Wu},pdfsubject={Choice theory},
 pdfkeywords={Path independence, choice rules, acceptant expansion, substitutability, capacity constraints}]{hyperref}
\newtheoremstyle{claim}{7pt}{7pt}{\itshape}{0pt}{\color{ink}\bfseries}{.}{.5em}{}
\theoremstyle{claim}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\setlist{leftmargin=1.8em,itemsep=2pt,topsep=4pt,parsep=0pt}
\newcommand{\head}[1]{\par\medskip\noindent{\color{ink}\bfseries #1.}\enspace}
\newcommand{\slack}{\sigma_C}
\newcommand{\surface}[1]{\section{#1}\markboth{#1}{}}
\fancypagestyle{front}{\fancyhead{}}
\begin{document}
\thispagestyle{front}
{\noindent\small\color{accent}\textsc{Choice theory}\hfill\textsc{Preprint}\par}
\vspace{3mm}
{\color{accent}\hrule height .9pt}
\vspace{5mm}
{\noindent\fontsize{24}{27}\selectfont\color{ink}\bfseries Filling every seat under path independence\par}
\vspace{3mm}
\noindent{\color{muted}Contributed by}\enspace{\large\bfseries Shijun Wu}\quad{\small\color{muted}UNSW Sydney}\hfill
{\small\color{muted}\hyperref[sec:check]{Verification and AI use on page~\pageref*{sec:check}}}\par
\vspace{5mm}
\noindent\textbf{Abstract.}\enspace
Can a school with $q$ seats and $n$ applicants fill as many seats as possible on each list while retaining its original choices and preserving path independence? We resolve two conjectures of Chambers and Yenmez (\href{https://arxiv.org/abs/2608.07022v1}{arXiv:2608.07022v1}). For $q\le 3$, every path-independent rule respecting capacity admits such an expansion. With four seats and seven applicants, a path-independent rule passes their Hall test on every list and falls at most one seat short on each, yet has no expansion. Two overlapping lists force five offers on their intersection. Both the capacity and the population are minimal for such a failure, even without the shortfall bound. Under the one-seat shortfall bound, Hall guarantees expansion for all path-independent rules exactly when $q\le 3$ or $n\le q+2$. At every size outside this region, one exchange on a single list of $q+1$ applicants can reverse expandability without changing any choice count. In the seven-applicant example it changes the number of expansions from zero to 48.
\par\medskip\noindent{\small\textit{Keywords.} Path independence, choice rules, acceptant expansion, substitutability, capacity constraints.}
\surface{The expansion problem}\label{sec:model}
Let $E$ be a set of $n$ applicants. A choice rule selects $C(X)\subseteq X$ from each menu $X\subseteq E$.
It is \emph{path independent} if screening one group before a merger leaves the final choice unchanged,
\begin{equation}\label{pi}
 C(X\cup Y)=C(X\cup C(Y)) \qquad (X,Y\subseteq E).
\end{equation}
Fix an integer $q\ge1$ with $|C(X)|\le q$ for all $X$. An \emph{expansion} is a path-independent rule $D$ satisfying
\[
 C(X)\subseteq D(X)\subseteq X,\qquad |D(X)|=\min(q,|X|)\quad (X\subseteq E).
\]
The size condition is $q$-acceptance. We allow empty choices on nonempty menus unless stated otherwise.

Chambers and Yenmez \cite[Section~3]{cy} give a four-seat counterexample to their
earlier existence claim \cite[Theorem~4]{cy17}. They prove existence under substitutability
and the law of aggregate demand \cite[Theorem~3]{cy}. For nonempty choices on nonempty
menus, SCOPE~\cite{scope5} reports existence by enumeration for $1\le n\le5$ and all $q\ge1$.

For $q=2$ with nonempty choices, an alternative proof uses the Aizerman--Malishevski
representation \cite[p.~19]{cy}. Reverse its orders so that $C$ takes all possible
last items on each menu. Each triple has an item
never last, so extend the orders to a maximal Arrow single-peaked domain.
By Slinko~\cite{slinko}, as stated in \cite[Lemma~2.28]{ttt}, there are two possible
last items when $n\ge2$. Keeping only orders ending in one of them and deleting it
preserves maximality. For any nonsingleton menu, repeat such deletions outside
it until both last items lie in it, at the latest when only the menu remains.
The retained orders are unchanged on the menu.
A third last item would violate the triple condition. Taking all possible last items
therefore fills the seats, retains $C$ and preserves path independence since
screening keeps each order's last item.

Theorems~\ref{small} and~\ref{seven} settle the conjectures in questions 3 and 1 of \cite[Section~8]{cy}, respectively.
Theorem~\ref{region} gives the sharp boundary for Hall sufficiency with at most one vacancy per menu.

\clearpage
\surface{Three seats always suffice}\label{sec:amend}
For $X\subseteq Y$, \emph{substitutability} and \emph{consistency} respectively mean
\[
 C(Y)\cap X\subseteq C(X),\qquad
 C(Y)\subseteq X\ \Longrightarrow\ C(X)=C(Y).
\]
Together they are equivalent to \eqref{pi} \cite[p.~4]{cy}.
Indeed, $C(Y)=C((Y\setminus X)\cup C(X))$ implies substitutability.
If $C(Y)\subseteq X$, then $C(Y)=C(X\cup C(Y))=C(X)$.
Conversely, substitutability gives
$C(X\cup Y)\subseteq X\cup C(Y)\subseteq X\cup Y$, so consistency
gives \eqref{pi}. It suffices to check both properties one deletion at
a time. At the target sizes, substitutability implies consistency.
Indeed, if $C(Y)\subseteq X\subseteq Y$, substitutability gives $C(Y)\subseteq C(X)$,
and the target sizes give $|C(X)|\le |C(Y)|$, hence equality of the sets.

Assume henceforth in this section that $C$ is path independent.
For each $B$ in its image, let $U_B$ be the union of all
menus choosing $B$. The union of two such menus again chooses $B$ by
\eqref{pi} and $C(B)=B$. Finiteness and consistency then give
\[
  C(X)=B \quad\Longleftrightarrow\quad B\subseteq X\subseteq U_B .
\]
Call $U_B$ a \emph{closed menu}. A menu $X$ is \emph{deficient} if its slack
$\slack(X)=\min(q,|X|)-|C(X)|$ is positive.

Chambers and Yenmez \cite[Remark~1]{cy} state the amendment below and an equivalent
test on all relevant submenus. The construction goes back to Johnson and Dean
\cite[Theorem~6]{jd}. For nonempty choices on nonempty menus, Caspard and Monjardet
\cite[Proposition~8(4) and Corollary~6, eq.~(6)]{cm} give the deletion test and update
for convex geometries, adding $U_B\setminus\{y\}$ as a closed set.
We prove the test directly allowing empty choices. To respect capacity we apply it
at a minimal deficient closed menu.

\begin{lem}\label{safe}
Let $C$ be path independent and $U=U_B$. For $y\in U\setminus B$, add $y$ exactly at the menus
choosing $B$ that contain $y$. The result is path independent if and only if
$y\in C(U\setminus\{b\})$ for every $b\in B$. Each $U\setminus\{b\}$ is closed.
\end{lem}
\begin{proof}
Necessity follows by deleting $b$ from $U$, since the smaller menu is
unchanged. For sufficiency, a subset of a modified menu retaining $y$
either contains $B$ and is also modified, or lies in some
$U\setminus\{b\}$ and already chooses $y$ by substitutability. All old
choices survive when available. A subset retaining an entire revised answer
has the same old answer by consistency and triggers the amendment exactly
when the larger menu does.

For closedness, fix $b\in B$. If $C(T)=C(U\setminus\{b\})$, adding $b$ to both menus gives
$C(T\cup\{b\})=C(U)=B$ by \eqref{pi}. Thus $T\subseteq U$ and $b\notin T$,
since otherwise $C(T)=B$ would contain $b$. This proves closedness.
\end{proof}
\begin{thm}\label{small}
If $q\le 3$, every path-independent rule with $|C(X)|\le q$ for every menu $X$ admits an expansion.
\end{thm}
\begin{proof}
If a menu is deficient, its closed upper endpoint is deficient too, since its
choice is unchanged and its target cannot decrease. Take an inclusion-minimal
deficient closed menu $U=U_B$. Then $R=U\setminus B$ is nonempty, $|B|<q$,
and all the deletions in Lemma~\ref{safe} attain their target sizes.

If $B$ is empty, take any $y\in R$. If $B=\{b\}$, take $y\in C(R)$, since $R$ attains its target.
Otherwise $|B|=2$ and $q=3$. When $|R|=1$, both deletions take its
sole element. When $|R|\ge2$, each deletion retains the other member of $B$
and takes two from $R$. Both pairs lie in $C(R)$ by substitutability.
They intersect because $|C(R)|\le 3$. Choose $y$ in the intersection.
The lemma gives a capacity-preserving amendment since every changed answer
grows from $|B|$ to $|B|+1\le q$. The sum of slacks decreases strictly, so
iteration terminates at zero.
\end{proof}

\clearpage
\surface{A minimal counterexample to Hall sufficiency}\label{sec:seven}
Write $R_C(X)=X\setminus C(X)$ and $d(X)=\max(0,|X|-q)$. Substitutability
means that rejection sets increase under inclusion. By \cite[Theorem~4]{cy}, an
expansion exists exactly when we can choose $S(X)\subseteq R_C(X)$ of size $d(X)$
for every $X$, with $S(X)\subseteq S(Y)$ whenever $X\subseteq Y$.
Indeed, take $S(X)=X\setminus D(X)$ in one direction. In the other, put
$D(X)=X\setminus S(X)$ and use the target sizes for consistency.

At a \emph{saturated} menu, where $|C(X)|=q$, the rejections cannot change.
They persist in every larger menu. Their union $H_C(X)$ over saturated submenus
of $X$ therefore consists of forced rejections. This yields the Hall inequality
\cite[Corollary~2]{cy}
\begin{equation}\label{hall}
 H_C(X):=\bigcup_{\substack{Z\subseteq X\\|C(Z)|=q}} R_C(Z),
 \qquad |H_C(X)|\le d(X)\qquad (X\subseteq E).
\end{equation}
Chambers and Yenmez \cite[p.~18]{cy} conjecture that \eqref{hall} suffices under
path independence and $\slack(X)\le1$ on every menu. Their Example~1
violates \eqref{hall}. Their Example~4 satisfies \eqref{hall} but violates consistency.
The next rule satisfies both Hall and path independence.

\begin{thm}\label{seven}
A path-independent rule on seven alternatives with four seats can satisfy
\eqref{hall}, have slack at most one, choose from every nonempty menu and
still admit no expansion. Both $q=4$ and $n=7$ are minimal among
path-independent counterexamples to Hall sufficiency, even without
the slack and nonemptiness requirements.
\end{thm}
\head{Construction}
We write sets by concatenating their elements. Let $E=pvxyrab$ and $T=rab$.
Call $p,v$ bases, $x,y$ branches and the elements of $T$ reserves. Define $C^-$ as follows.
\begin{enumerate}
\item With both branches present, take both and every present base.
If neither base is present, also take the first available item of $T$
in order $r,a,b$, if any.
\item With just one branch $z$ present, take $pvz$ if both bases are present.
If exactly one base and all three reserves are present, reject only the
entry in the table. In all other one-branch cases take everyone.
\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
Only base & Branch $x$ & Branch $y$\\ \midrule
$p$ & $r$ & $r$\\
$v$ & $b$ & $a$\\ \bottomrule
\end{tabular}
\end{center}
\item With neither branch present, take $pvr$ if all three are present. Otherwise take all.
\end{enumerate}

\head{Path independence}
The cases give the capacity and slack bounds directly. A menu of size at
most three is taken in full. A menu of size at least four yields three
or four choices. Deleting a rejected item leaves the choice unchanged.
In particular, deleting the rejected reserve from an exceptional five-item
menu leaves four items, all chosen.

Every base and branch is chosen whenever present. A reserve chosen with
two branches present has no base alongside it. A reserve chosen with
one branch present has at most one base alongside it. In either case,
deleting a branch leaves the reserve chosen. Deleting a base can only
add reserves. Deleting a reserve preserves the other chosen reserves
by the priority order, a fixed choice, or acceptance of all remaining
items. Thus both deletion properties hold.

\clearpage
\markboth{A minimal counterexample to Hall sufficiency}{}
\head{Local feasibility}
A saturated menu satisfies \eqref{hall} by substitutability. Menus of
size at most five satisfy it directly, since no proper subset contributes
a rejection there. The grand menu is saturated. The remaining cases are
the four unsaturated six-item menus. Each contains two exceptional five-item
menus, whose rejections determine the corresponding column below.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Item missing from $E$ & $p$ & $v$ & $x$ & $y$\\
\midrule
Original choice & $vxy$ & $pxy$ & $pvy$ & $pvx$\\
Forced rejections & $ab$ & $r$ & $ra$ & $rb$\\
Available additions & $r$ & $a$ or $b$ & $b$ & $a$\\
\bottomrule
\end{tabular}
\end{center}
Each column respects the bound of two forced rejections. Only the last
two columns are needed for the contradiction.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,
 menu/.style={draw=accent!75,fill=light,rounded corners=2pt,align=center,
 minimum width=51mm,minimum height=14mm,inner sep=3pt}]
\node[menu] (x) at (-3.25,0) {Menu $pvxrab$\\keep $pvx$, add $\boldsymbol a$};
\node[menu] (y) at ( 3.25,0) {Menu $pvyrab$\\keep $pvy$, add $\boldsymbol b$};
\node[menu,fill=warn!5,draw=warn!80,minimum width=73mm] (z) at (0,-2.05)
 {Intersection $pvrab$\\keep $pvr$, inherit both $\boldsymbol a$ and $\boldsymbol b$};
\draw[->,thick,color=muted] (x.south) -- node[left,xshift=-2mm,font=\footnotesize]{delete $x$} ([xshift=-19mm]z.north);
\draw[->,thick,color=muted] (y.south) -- node[right,xshift=2mm,font=\footnotesize]{delete $y$} ([xshift=19mm]z.north);
\end{tikzpicture}
\par\smallskip\footnotesize\color{muted}Figure 1. Two individually forced additions require five places on a four-seat menu.
\end{center}
\head{Why expansion fails}
On $pvxrab$, the submenus $pxrab$ and $vxrab$ force rejection of $r$ and $b$,
respectively. The fourth choice must be $a$. On $pvyrab$, the submenus
$pyrab$ and $vyrab$ force rejection of $r$ and $a$, so the fourth choice must be $b$.
Substitutability carries both additions to $pvrab$, which must also retain $pvr$.
This is a clash of locally admissible choices in the sense of \cite[Appendix~B]{cy}.

\head{Minimality}
By Theorem~\ref{small}, a counterexample requires $q\ge4$.
If $n\le q$, take everything. If $n=q+1$, reject just one originally
rejected applicant on $E$ and take everything elsewhere.
For $n=q+2$, put $B=C(E)$, $R=E\setminus B$ and
$R_i=R_C(E\setminus\{i\})$. Each $R_i$ is a nonempty subset of $R$ by capacity
and substitutability. An expansion exists exactly when some pair in $R$
intersects every $R_i$. Indeed, the two rejections on $E$ must include the
unique rejection on each $(q+1)$-menu. Conversely, reject such a pair on $E$,
one member of each intersection on the corresponding $(q+1)$-menu, and nobody
on smaller menus. These rejection sets increase under inclusion.

For $i\in R$, consistency gives $R_i=R\setminus\{i\}$, which meets
every pair in $R$. If $|B|\le2$, select one element of $R_i$ for
each $i\in B$ and extend the result to a pair, possible since $|R|\ge2$.
If $|R|=2$, use $R$. If $|R|=3$, the sets $R_i$ of size one come from
saturated menus. Their union has size at most two by \eqref{hall} at $E$.
Any pair in $R$ containing this union meets all larger $R_i$ as well.
For $n=6,q=4$, either $|B|\le2$ or $|R|\le3$. This covers every
case with $n\le6$ and proves Theorem~\ref{seven}.\hfill$\square$

\medskip
The same argument proves sufficiency for $n=q+2$ under \eqref{hall}
and $\slack(E)\le1$, since $|R|=2+\slack(E)\le3$.
This observation supplies the positive boundary of the next result.

\clearpage
\surface{When the guarantee holds}\label{sec:region}
\begin{thm}\label{region}
Fix $n\ge0$ and $q\ge1$. Consider path-independent rules satisfying \eqref{hall}
with slack at most one on every menu. An expansion is guaranteed for all such rules if and only if
\[
                    q\le3 \qquad\text{or}\qquad n\le q+2 .
\]
The boundary is unchanged if the slack bound applies only to $E$,
with Hall still required on all menus. At every size outside the region
there exist two path-independent rules satisfying \eqref{hall} with slack at most one on every menu.
Both choose from every nonempty menu and their counts agree everywhere.
They differ by one exchange on a single $(q+1)$-menu where both choose $q$.
Exactly one admits an expansion.
\end{thm}
For $q\le3$ use Theorem~\ref{small}. For $n\le q$ take everyone.
For $n=q+1$ reject one member of $E\setminus C(E)$ on $E$ only.
For $n=q+2$, the pair argument of Section~\ref{sec:seven} applies since
$|E\setminus C(E)|=2+\slack(E)\le3$. We prove necessity by constructing the pair of rules.

\subsection{From zero to 48 expansions with one exchange}\label{sec:count}
Let $C^+$ agree with $C^-$ except on $vyrab$, where it rejects $b$ instead of $a$.
All four-item submenus of $vyrab$ take everyone. The two immediate supersets, obtained by
adding $p$ or $x$, choose $pvy$ and $vxy$, respectively. Both require only
$v$ and $y$ to survive, so the deletion checks still hold. The table lists
forced rejections on six-item menus and the five-seat rejections used in Section~\ref{sec:lift}.
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
Item missing from $E$ & $p$&$v$&$x$&$y$&$r$&$a$&$b$\\
\midrule
$H_{C^-}$ & $ab$&$r$&$ra$&$rb$&$ab$&$rb$&$ra$\\
$H_{C^+}$ & $b$&$r$&$rb$&$rb$&$ab$&$rb$&$ra$\\
Rejection at five seats & $b$&$r$&$r$&$b$&$b$&$b$&$r$\\
\bottomrule
\end{tabular}
\end{center}
Both rules choose $P=pvxy$ on $E$ and force $rab$ there. Thus $C^+$
also satisfies \eqref{hall}. On both six-item menus in Figure~1 only $a$ can now be added.

\head{Three ways to fill the six-item menus}
Count distinct rules on the labelled set $E$. Every menu containing $P$
already chooses $P$. For $i\in P$, let $t_i$ be the reserve added on
$E\setminus\{i\}$. The table gives $t_x=t_y=a$, $t_p\in\{r,a\}$ and $t_v\in\{a,b\}$.
On $xyrab$ we must retain $xyr$ and inherit both $t_p$ and $t_v$. This excludes
$(a,b)$, leaving $(t_p,t_v)\in\{(r,a),(r,b),(a,a)\}$.

\head{Four independent choices for each pair}
Consider the five-item menus with two members of $P$. The saturated
menus $pxrab,pyrab$ choose both $a,b$, and $vxrab,vyrab$ choose both
$r,a$. Each retains every required reserve. The other two menus,
$xyrab$ and $pvrab$, must choose $xyr\cup\{t_v\}$ and $pvra$, respectively.
On a five-item menu with exactly three members of $P$ and $i$ missing,
take $t_i$ if present. On $E\setminus\{i,t_i\}$ either remaining reserve works,
since the other six-item superset chooses $P$. These four free menus are distinct.
Their six-item supersets are fixed and their four-item submenus take everyone,
so the choices are independent. All single deletions respect substitutability,
and the target sizes give consistency. Together with Theorem~\ref{seven}, this gives
\[
 \#\{\text{expansions of }C^-\}=0,\qquad
 \#\{\text{expansions of }C^+\}=3\cdot 2^4=48.
\]

For later use, fix the expansion $F_4$ with $(t_p,t_v)=(r,b)$.
On the four free menus $E\setminus\{i,t_i\}$ for $i=p,v,x,y$,
choose reserves $b,r,r,r$, respectively.

\clearpage
\markboth{When the guarantee holds}{}
\subsection{Extending the comparison to all remaining sizes}\label{sec:lift}
Fix $q\ge4$ and $n\ge q+3$. The following observation explains the size of the exchange.

\head{Why only one exchange}
Suppose two path-independent rules agree on every proper submenu of $X$,
and their answers at $X$ are distinct but equally large. If two items
were chosen only by the first rule, delete one. The other must survive
under the first rule by substitutability. The second rule's answer cannot
change by consistency. This contradicts agreement on that submenu. Equal
sizes now give exactly one item in each set difference.

\head{Construction on the core}
Use $pvxyrab$ as a core. For each number $i$ of remaining seats let $F_i$
be a rule filling $\min(i,|X|)$ seats on every core menu $X$.
At $i=4$ the inputs use $C^-$ or $C^+$, and $F_4$ completes $C^+$.
At other capacities the inputs share $F_i$. We need the pointwise inclusions
\begin{equation}\label{nest}
 F_3\subseteq C^-\cap C^+,\qquad C^+\subseteq F_4,\qquad
 C^-\cup C^+\cup F_4\subseteq F_5 .
\end{equation}

\head{Below four seats}
For $i=0,1,2$ take the first $i$ available items in order $p,v,x,y,r,a,b$,
or all if fewer are available. These rules are nested and substitutable.
At three seats use the same order, except that when the members of $P$
present are exactly $px$ or $py$, use $a,r,b$ for the last seat.
Thus $F_0\subseteq F_1\subseteq F_2\subseteq F_3$.
Deleting a member of either exceptional pair opens a second reserve seat.
The first available reserve in the modified order is among the first two
in the ordinary order. Deletion into such a pair from three members of $P$
loses no chosen reserve. All other deletions follow a fixed order.
Thus $F_3$ is substitutable, and the target sizes give path independence
for all four rules by Section~\ref{sec:amend}.

When the members of $P$ present are exactly $pv,xy,vx$ or $vy$, both inputs allow the first available reserve in
order $r,a,b$. For $px,py$ the exception avoids $r$ when all reserves
are present. With fewer than two members of $P$ both inputs take everyone.
With at least three they take all available members of $P$.
This proves the first inclusion in \eqref{nest}.

\head{Above four seats}
At five seats reject $rb$ on the full core and use the last row of the
table in Section~\ref{sec:count} on six-item menus. At six seats reject $b$ on the full core.
Take everyone elsewhere, including at capacities above six.
Each five-seat rejection on a six-item menu belongs to $rb$, so rejections
increase under inclusion. Thus $F_5,F_6,\ldots$ are substitutable. They attain their targets and hence are
path independent. They are nested since $b\in rb$. The table and the full core give
\[
 R_{F_5}(X)\subseteq H_{C^-}(X)\cap H_{C^+}(X).
\]
Substitutability gives $H_{C^\pm}(X)\subseteq R_{C^\pm}(X)$.
Also $F_4$ must reject $H_{C^+}(X)$ since it expands $C^+$.
Thus $C^-,C^+$ and $F_4$ all lie in $F_5$, proving \eqref{nest}.

\head{Adding priority alternatives}
Order the $n-7$ additional applicants by priority. On a menu with priority set
$A$ and core set $X$, take the first $\min(q,|A|)$ members of $A$.
On $X$ use $F_i$ for $i=\max(0,q-|A|)$ unless $i=4$.
Fix $A_*$ of size $q-4$, possible since $n-7\ge q-4$.
At $i=4$ one rule always uses $C^+$. The other uses $C^-$ if $A=A_*$
and $C^+$ otherwise.

Deleting a chosen priority leaves no core seat or increases core capacity
by one. Nesting preserves surviving choices. A rejected priority occurs
only when priorities alone exceed capacity, so its deletion changes nothing.
Core deletions obey both properties at the given capacity.
Thus both inputs are path independent, choose from every nonempty menu
and have slack at most one.

\clearpage
\markboth{When the guarantee holds / Verification and scope}{}
\head{Why Hall is preserved}
At a menu attaining its target, substitutability bounds forced rejections by $d$.
A deficient menu $A\cup X$ has $|A|=q-4$. Every submenu chooses all its priorities.
Let $C$ be the core rule $C^-$ or $C^+$ used at $A$.
Saturated submenus with priority set $A$ contribute only rejections in $H_C(X)$
at four core seats. With fewer priorities there are at least five core seats.
By nesting, all rejections then lie in the five-seat rejection set on the same
core submenu, hence in $H_C(X)$ by monotonicity. Thus at most
$\max(0,|X|-4)=d(A\cup X)$ rejections are forced.

\head{Opposite answers}
An expansion of the rule using $C^-$ at $A_*$ must retain all of $A_*$
on $A_*\cup X$. Removing $A_*$ from each answer yields a substitutable core
rule choosing $\min(4,|X|)$ items on every $X$ and retaining $C^-(X)$.
By Section~\ref{sec:amend} it would expand $C^-$, contrary to Theorem~\ref{seven}.

For the other input take the same priorities and $F_i(X)$ at every $i$,
including $i=4$. This contains the input, attains every target and is path
independent by the same deletion argument since
$F_3\subseteq C^+\subseteq F_4\subseteq F_5$.
The inputs have identical counts and differ only on $A_*\cup vyrab$, of size
$q+1$, where both take the $q-4$ priorities and four core items.
This proves Theorem~\ref{region}.\hfill$\square$

Outside the region, some rules still work, for instance a fixed priority rule filling up to $q$ seats.

\section{Verification and scope}\label{sec:check}
Lean 4.37.1 verified seven formal statements covering Theorems~\ref{small}--\ref{region}, both slack bounds,
the counts in Section~\ref{sec:count} and a bijection between expansions of $C^+$ and
$\{0,1,2\}\times\{0,1\}^4$. The statements and proofs are in
\textit{Challenge.lean} and \textit{Solution.lean}, separate from this preprint.

Python enumeration by rejection sets recovered the same 48 expansions.
Each passed \eqref{pi} on all $128^2$ ordered pairs. Both inputs and $F_0,\ldots,F_7$
matched Lean on all 128 menus. We do not address the complexity of deciding
expandability or the completeness of the propagation heuristic
\cite[Section~8 and Appendix~D]{cy}.

\head{Use of AI}
OpenAI Codex identified the conjectures, constructed the counterexample,
developed the proofs, wrote the Lean and Python code, and drafted and revised
the manuscript. Astra and Claude Fable assisted with checks.
This preprint has not been peer reviewed.

\end{document}